\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{000000}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={One-dimensional lifts of Hanner polytopes},
 pdfauthor={Mack Grenfell},
 pdfsubject={Face counts, subdivisions and Kalai's conjecture},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em#1}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\begin{document}
\color{ink}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries One-dimensional lifts\\of Hanner polytopes\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Suppose a centrally symmetric $d$-polytope projects along a line onto
a Hanner polytope. Then it has at least $3^d$ nonempty faces, including
the polytope itself. In particular this holds for every lift by one
dimension of a cube or a cross-polytope. The argument counts cells in
a subdivision by the rank of an incidence matrix over the field of two
elements. A relative form also handles higher-dimensional projections
with box fibers under a nesting condition on collapsed coordinates. The
finite counting argument is checked in Lean.
\par\endgroup

\section{Projections along a line}
Write $N(P)$ for the number of nonempty faces of a polytope $P$,
including $P$. Kalai \cite{kalai} conjectured $N(P)\ge3^d$ for every
centrally symmetric $d$-polytope. Hanner polytopes attain this number.
They are built from centered segments using Cartesian products and
free sums, the latter given in complementary subspaces by
$A\oplus B=\operatorname{conv}((A,0)\cup(0,B))$.

\begin{theorem}\label{line}
Let $P$ be a centrally symmetric polytope of dimension $b+1$ and
let a linear projection map $P$ onto a Hanner polytope $K$ of
dimension $b\ge1$. Then
\[
                         N(P)\ge 3N(K)=3^{b+1}.
\]
\end{theorem}
The fibers may be points or segments. Vertices may project anywhere
in $K$, and no affine section of the projection is required.
Equality is attained by $P=K\times[-1,1]$.
For example, a centrally symmetric six-polytope projecting onto
a five-cube has at least $729$ nonempty faces.
By polarity the result also applies whenever a central hyperplane
section of the original polytope is Hanner. Indeed, the polar in the
section plane is the projection of the polar, and polarity exchanges
products with free sums while preserving $N$.

Wu and Peng \cite{wp} prove the conjectured bound for images and
central sections of a Hanner polytope in codimension one. Here the
Hanner hypothesis is on the image, and the count is for the source.
Sanyal and Winter \cite{sanyal} establish the bound for proper
locally anti-blocking polytopes. We impose no coordinate symmetry on $P$. In \cite{fp} the case of a cross-polytope $K$ is proved by a different method, together with a result for polygons as fibers over the vertices of a Hanner polytope.

\paragraph{The incidence property.}
Center both polytopes at zero and work in their linear spans.
For nonempty faces $F,G$ write $F\vee G$ for the least face containing both.
The property of the base used in the proof is
\[
           F\vee G=K\quad\Longleftrightarrow\quad
                 F\cap(-G)\ne\varnothing .                         \tag{1}
\]
This holds for a segment. In a product both tests require success in
every coordinate, by the description of nonempty faces as products.
For a free sum, the proper faces, including the empty face,
are pairs of proper faces with empty coordinates allowed. Two such
pairs admit a proper common upper bound exactly when they do so in
both factors. Their intersection after negating the second is nonempty
if and only if at least one coordinate intersection is nonempty.
These descriptions follow by maximizing the two components of a
linear functional, rescaling to equal positive maxima for a join of
nonempty proper faces. If one argument is the whole polytope and the
other is nonempty, both tests in (1) hold directly. This proves (1)
by induction and also shows that $N$ multiplies under both operations.
Theorem~\ref{line} thus applies equally to a combinatorially Hanner
base with its usual antipodal action.

\section{The upper graph}
Choose a complementary subspace to the kernel and write
\[
         P=\{(x,t):x\in K,\ -r(-x)\le t\le r(x)\}.
\]
The upper roof $r$ is concave and piecewise affine and can have either sign. Let $\Sigma$ be its subdivision of $K$, consisting of the projections of graph faces exposed by objectives with strictly positive vertical coefficient. These are the domains of affinity of $r$ and their faces. Include all nonempty cells. Every face of such a graph face is still a graph face, by perturbing the objective. The projection on the upper graph is one-to-one.

For a nonempty face $S$ of $K$ let $m_S$ be the number of cells with carrier $S$, the least base face containing them. Let $Z$ be the family of \emph{nonempty} faces $F$ of $K$ over which every fiber is a point. This family is a downset on the nonempty faces, closed under negation. Each $F\in Z$ is a cell, since its unique lift is affine on $F$ by convexity, and is exposed by a horizontal objective perturbed slightly upwards. Equivalently, among the finitely many vertices the horizontal objective has a positive gap outside the preimage of $F$ and the perturbation can be chosen constant on its affine lift.

The number of nonempty faces is
\[
                   N(P)=N(K)+2\bigg(\sum_{S\ne\varnothing}m_S-|Z|\bigg). \tag{2}
\]
Indeed the horizontal objectives expose all nonempty base preimages. Such a preimage is upper or lower exactly when its base face lies in $Z$, and then it is both. Conversely a face with both kinds of exposing objectives is exposed by a convex combination with zero vertical coefficient. Counting these three lists gives (2).

\section{Two incidence sums}

All the following matrices are over $\mathbb{F}_2$. For a base face $S$ or graph cell $C$ write
\[
        v_S=(\mathbf{1}_{F\subseteq S})_{F\in Z},\qquad
        v_C=(\mathbf{1}_{F\subseteq C})_{F\in Z}.
\]
We shall use the two identities
\begin{align*}
     m_S&\equiv1\pmod2,\qquad v_S=\sum_{\operatorname{car}C=S}v_C,       \tag{3}\\
     0&=\sum_{C\in\Sigma}v_C v_C^\top.                                  \tag{4}
 \end{align*}

For (3), cells carried by $S$ are the interior cells of the subdivision restricted to $S$. Their number is odd by the relative Euler characteristic of a ball modulo its boundary, also for a point. If $F\in Z$ and $F\subsetneq S$, take the link of the cell $F$ in that subdivision. This is a closed ball of dimension $\dim S-\dim F-1$. Its cells off the boundary correspond exactly to the cells carried by $S$ containing $F$. Their number is again odd. For $F=S$ there is exactly one such cell and for $F\not\subseteq S$ there are none. This proves (3).

For (4), the $(F,G)$ entry counts upper cells containing both $F$ and $G$. If there are any, their intersection $H$ is the least such cell. Its carrier equals $F\vee G$. In fact intersect any common cell with the face $F\vee G$ of the base. This intersection is another common cell, since cutting by a supporting hyperplane takes a face, so $H\subseteq F\vee G$. The reverse carrier inclusion is forced by containment of $F,G$.

Crucially $H$ is on the boundary of $K$. Otherwise (1) gives a point $x\in F$ with $-x\in G$. Their unique lifts are antipodes by central symmetry. No proper face of $P$ contains both, because their midpoint is the interior point $0$. But the graph over $H$ is just such a face. This proves the boundary claim.

Thus the link of $H$ in $\Sigma$ is a closed ball. All its nonempty cells count the strict cofaces of $H$, so there are an odd number of strict cofaces by Euler characteristic. Including $H$ makes the number even, proving (4). The link descriptions here follow by cutting a small transverse sphere at a relative interior point of the boundary cell, perpendicular to its span of directions. The tangent cone of the base face or polytope cuts out a ball on this sphere, with boundary where its supporting constraints through the cell are tight. This includes a zero-dimensional ball when the cell is a facet.

\paragraph{The rank bound.}

On the one hand
\[
          B=\sum_{S\ne\varnothing}v_Sv_S^\top
           =[\mathbf{1}_{F\vee G=K}]_{F,G\in Z}
           =[\mathbf{1}_{F\cap(-G)\ne\varnothing}]_{F,G\in Z}.
\]
The first equality after the sum counts common upper bounds including $K$, even on every nontrivial interval of the face lattice by the Euler relation. The second equality uses (1). Let $R_{F,G}=\mathbf{1}_{F\subseteq G}$ on $Z$ and $\sigma$ be its permutation of indices by negation. Then $B=R^\top R\sigma$ by counting nonempty faces of the intersection. All those faces belong to $Z$ by downward closure, and their count is odd if the intersection is nonempty, by the Euler relation. Thus $B$ is invertible, since $R$ is triangular with unit diagonal in an inclusion order.

On the other hand let $V_S$ have the $m_S$ columns $v_C$ of cells carried by $S$. Equations (3) and (4) imply
\[
               B=\sum_{S\ne\varnothing}
                V_S\big(\mathbf{1}\mathbf{1}^\top+I_{m_S}\big)V_S^\top .
\]
The middle matrix kills the all-ones vector since $m_S$ is odd. Subadditivity of rank gives
\[
                       |Z|\le\sum_{S\ne\varnothing}(m_S-1).
\]
Substitution in (2) proves the theorem. $\square$

\section{An exact rank identity}
For this section let $\Sigma$ be any polytopal subdivision of a polytope $K$, with no symmetry assumption. Index by all nonempty cells of the subdivision $\Sigma$. Write $A_{FG}=1$ if the carriers of $F,G$ have join $K$ and no cell of $\Sigma$ contains both $F,G$, and $A_{FG}=0$ otherwise. Then
\[
                         \operatorname{rank}_{\mathbb{F}_2} A
                              =|\Sigma|-N(K).                       \tag{5}
\]
Indeed use every cell as a row label in (3). The identity remains true by exactly the same link count, with the following additional interior case. If a row label is carried by $S$, every cell containing it in the subdivision of $S$ has carrier $S$. Its link in $S$ is a sphere because it is an interior cell. Counting all its cofaces, including itself, gives odd parity, also when the cell is full-dimensional.

The first sum $\sum v_Sv_S^\top$ now tests whether the two carriers have top join. In the second sum $\sum v_Cv_C^\top$, if a common cell exists the least such cell has that same join as carrier. It contributes parity one at the top by the sphere link, zero otherwise by the ball link. Thus the sum of the two matrices is $A$. It factors as $V D V^\top$, with $V$ the square inclusion matrix on $\Sigma$, triangular with unit diagonal, and $D$ block diagonal on the carriers, with blocks $I+\mathbf{1}\mathbf{1}^\top$ of respective sizes $m_S$. Each block has kernel exactly the constants, which proves (5).

In a roof subdivision the entry $A_{FG}$ therefore tests whether the
lifts have no common proper face exposed by an objective with
nonnegative vertical coefficient. A horizontal objective can contain
both in a proper maximizing face exactly when their carriers have a
proper common upper bound.

\paragraph{Consequences at equality.}
Return to the setting of Theorem~\ref{line}. On the singleton labels $Z$ put
\[
    H_{FG}=\mathbf{1}_{\text{no common upper graph cell contains }F,G}.
\]
This matrix tests incompatibility in the upper subdivision regardless of carrier. In particular it does not include the horizontal common-face test in (5). Write $D_S$ for the diagonal selector of faces in $Z$ contained in $S$. Then
\[
      V_S(I+\mathbf{1}\mathbf{1}^\top)V_S^\top = D_SHD_S,\qquad
      \sum_{S\ne\varnothing}D_SHD_S=B.                                  \tag{6}
\]
To check the first equality, if $F,G\subseteq S$ are compatible then their least common cell lies in $S$. All cells in the subdivision of $S$ containing this common cell and carried by $S$ have odd total number by the same link argument as for (3), also when the least cell is itself carried by $S$. Incompatibility makes that number zero. Since $v_Sv_S^\top$ is the all-ones matrix on the selected labels, (6) follows.

Let $r_S=\operatorname{rank} D_S H D_S$. In particular $r_S$ is even since $H$ is alternating, and $r_S$ cannot decrease on passing to larger carriers by principal restriction. The precise excess is
\[
   \frac{N(P)-3N(K)}2
   =\sum_S(m_S-1-r_S)+\left(\sum_S r_S-|Z|\right).
\]
Every displayed summand and the final parenthesis are nonnegative. Thus at equality every $m_S=1+r_S$, and the column spaces of $D_SHD_S$ form a direct sum. They are pairwise orthogonal for $B^{-1}$. Indeed multiplying (6) by $B^{-1}$ on the right gives a sum of endomorphisms equal to the identity with complementary ranges. These are the coordinate projections along the other ranges. In particular
\[
   (D_SHD_S) B^{-1}(D_THD_T)=0\qquad(S\ne T).
\]
At equality two distinct upper cells on the same carrier cannot have the same singleton subfaces. Their column difference would be a nonzero vector of even coordinate sum killed by $V_S$, whereas $V_S$ is injective on the even-sum space because the first matrix in (6) has full possible rank $m_S-1$. 

\section{A relative bound}
Let $\Sigma$ be a polytopal subdivision of a Hanner polytope $K$. Write $\operatorname{car} C$ for the least face containing a cell and $m_S$ for the number of nonempty cells carried by $S$. Let $Z$ be an antipodally invariant downset of nonempty faces. Suppose that if two cells have carriers $F,G\in Z$ with $F\vee G=K$, no common cell of $\Sigma$ contains both. Then
\[
                              \sum_{S\notin Z}m_S\ \ge\ N(K),       \tag{7}
\]
where all sums on base faces omit the empty face. In particular one does not need the subdivision to be trivial on $Z$.

Here is a proof over $\mathbf{F}_2$. Use the square incidence matrix $R_{C,D}=\mathbf{1}_{C\subseteq D}$ on the nonempty cells of $\Sigma$. Write $D$ for the block diagonal matrix whose block on each carrier $S$ is $I+\mathbf{1}\mathbf{1}^\top$ of size $m_S$. The matrix $RDR^\top$ tests whether the two carriers have top join and no common cell contains the two labels. This is the interior and boundary link argument of (5), which works without regularity of the subdivision. Namely the number of cofaces of a cell $C$ carried by $S$ has parity $\mathbf{1}_{\operatorname{car} C\le S}$, by the relative Euler characteristic on its link. The number of cofaces of two cells is zero if there is no common cell, and otherwise has parity one precisely if the least common cell is interior. The carrier of this least common cell is the join of the original carriers by cutting it by that base face.

Use $W$ for the list of cells carried by members of $Z$, $R_W$ for the principal incidence block and $B$ for the $|W|\times|Z|$ matrix of the carrier map, $B_{C,F}=\mathbf{1}_{\operatorname{car} C=F}$. The hypothesis implies
\[
           (RDR^\top)[W,W]=B J B^\top,\qquad
           J_{FG}=\mathbf{1}_{F\vee G=K}\quad(F,G\in Z).
\]
The matrix $J$ is invertible as in Section~3. After a column permutation by negation it is the intersection matrix, factored using lower incidence on the downset. Moreover $B^\top B=I$ since each $m_F$ is odd. The coface parity calculation gives
\[
                            R_W B=B R_Z
\]
where $R_Z$ is incidence on the base downset.

In fact there is the stronger conclusion
\[
                   \sum_{S\notin Z}(m_S-1)\ \ge\ |W|.                \tag{8}
\]
The sum of contributions from outside $Z$ gives the matrix
\[
                    M=B J B^\top + R_W D[W,W] R_W^\top.
\]
Conjugate this by $R_W^{-1}$ on the left and its transpose on the right. The result is
\[
                 D[W,W]+ B R_Z^{-1} J R_Z^{-\top} B^\top .
\]
The first term acts as identity on $\ker B^\top$ and as zero on $\operatorname{im} B$. The second acts as zero on the former and is invertible on the latter. The two spaces are complementary by $B^\top B=I$. Thus $M$ has rank $|W|$. Every outside block in $D$ has rank $m_S-1$, proving (8) and hence (7).

\section{Higher-dimensional box fibers}
Let $P=-P\subseteq U\oplus\mathbb{R}^k$ be a full-dimensional polytope, with $k\ge1$. Denote its fiber at $x$ by $P_x$. Suppose it projects onto a Hanner polytope $K\subset U$ and every fiber is an axis-parallel box. Zero lengths in any number of coordinates are allowed. For each nonempty face $F\le K$ write
\[
        I(F)=\{i:\text{the $i$th interval is a point everywhere on }F\}.
\]
The entire polytope counts as a face. In fact the set $I(F)$ can be read at any one relative interior point, by nonnegative concavity of the interval lengths.

\begin{theorem} Assume that whenever $F,G$ are intersecting nonempty faces of $K$, the two sets $I(F),I(G)$ are nested by inclusion. Equivalently, on each vertex star, the sets $I(F)$ form a chain. Then
\[
                                  N(P)\ge3^k N(K).
\]
\end{theorem} In particular it suffices that each vertex fiber have dimension at least $k-1$. Global nesting of the singleton downsets for the different coordinates also suffices. There is no restriction on the positions of any of the boxes, or the projections of other vertices. 

For a subset $A\subseteq[k]$ choose signs $\epsilon_i\in\{-1,1\}$ for $i\in A$. Take the subdivision $\Sigma$ of $K$ induced by the concave roof
\[
       x\longmapsto
              \max_{y\in P_x}\sum_{i\in A}\epsilon_i y_i
                   =\sum_{i\in A}\max_{y\in P_x}\epsilon_i y_i .
\]
For $A=\varnothing$ this is the trivial subdivision. Let $Z$ consist of faces $F$ with $I(F)\cap A\ne\varnothing$. Suppose cells carried by $F,G\in Z$ have top carrier join. Since $F$ meets $-G$ and $I(-G)=I(G)$, the nesting hypothesis gives some $i\in I(F)\cap I(G)\cap A$. Every cell of $\Sigma$ lies in a cell for the single summand $\epsilon_i y_i$. Indeed affinity of the sum of concave functions on it implies affinity of each summand there.

If there were a common cell, an upper graph face for that one summand would therefore meet both lifted $F$ and lifted $G$ over relative interior points. These two lifts are faces of the projection $(x,y)\mapsto(x,y_i)$ and map affinely one-to-one onto their carriers because $i$ is collapsed on both. A supporting face meeting their relative interiors contains them. It would then contain opposite points above $F\cap(-G)$, impossible for a proper graph face. This proves the hypothesis of (7).

Each cell carried by $S\notin Z$ gives a face of $P$ exposed by the chosen signed objective plus some base objective, taking the entire inverse image of the corresponding roof face. Its projection is that cell. On a relative interior fiber of $S$ all coordinates in $A$ have positive length. A coordinate in $A$ is fixed at the specified endpoint, and each other coordinate is unrestricted. Thus the face determines $A$ and all the signs by looking at a relative interior point of its projected cell. The counted lists are disjoint. By (7) each list has at least $N(K)$ members, and the $3^k$ choices prove the theorem. $\square$

\section{Scope of the estimate}
Already a centrally symmetric hexagon shows why one cannot simply drop
the incidence condition from the factor-three inequality. Take
\[
 K=\operatorname{conv}\{(\pm1,\pm1),(0,\pm2)\},\qquad
 P=\{(x,y,t):(x,y)\in K,\ |t|\le 1-|x|\}.
\]
There are $13$ nonempty base faces. The two vertical edges and their
four vertices are the six faces with singleton fibers. Each proper
nonempty base face carries one upper cell, and the interior carries
three, the two halves and the common dividing segment. Hence
$N(P)=13+2(15-6)=31<39$. This still exceeds $3^3$. The example
separates a failure of the comparison with the image from a failure
of Kalai's bound.

\paragraph{The finite argument in Lean.}
The formal proof uses an equivalent injectivity calculation.
Index rows by cells and columns by nonempty faces of $K$, and let
$B_{CS}$ indicate that the carrier of $C$ is $S$. Write $V$ for the
matrix with columns $v_C$ from Section~3 and $T$ for the matrix with
columns $v_S$. The hypotheses used there give
\[
 B^\top B=I,\quad VB=T,\quad VV^\top=0,\quad TT^\top
             \text{ invertible}.
\]
If $Bu+V^\top x=0$, multiplying first by $B^\top$ and then, separately,
by $V$ gives $u+T^\top x=0$ and $Tu=0$. Thus $TT^\top x=0$,
so both vectors vanish. The domain of this injection has dimension
$N(K)+|Z|$ and its codomain has dimension $|\Sigma|$. This gives
the required count before combining the three lists of faces.

\paragraph{What Lean checks.}
The repository \url{https://github.com/macklpgr/hanner-lifts} contains a Lean~4 proof of the finite implication for Theorem~\ref{line}. The theorem \texttt{Kalai.RoofRank.Data.Lists.faces} starts from finite ordered sets with the incidence and parity properties of Section~3, the separation of opposite labels, the three lists of faces and the count for the base. That these hypotheses hold for a projection, with the link parities and the induction over Hanner polytopes, is proved only in the text. Two more files check the finite steps of Sections~5 and~6. The exact rank identity of Section~4 and its consequences have written proofs only.

\section*{Contributions and use of AI}
The mathematics was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, working in Codex, found the theorems and proofs, wrote the text and the Lean proof, and reviewed them. Claude Opus~5.6 read the proof of Theorem~\ref{line} again, wrote the random test in the repository, compared the result with \cite{fp} and edited this version. No person has checked the proofs, and the paper has not been peer reviewed.

\end{document}